\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.6cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Uniform quotient Riesz bounds on finite Euclidean-end networks},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Riesz transform, Euclidean ends, finite-energy harmonic functions, resolvent, quotient norm}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Uniform quotient Riesz bounds]{Uniform quotient Riesz bounds on finite Euclidean-end networks}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\begin{document}
\begin{abstract}
For a chain of $m$ Euclidean ends joined by fixed smooth necks in dimension $n\ge3$, we construct a single linear correction by finite-energy harmonic gradients whose corrected Riesz norm is at most $Cp$ for every $2\le p<\infty$, uniformly in $m$. We establish the matching lower bound $c_n p$ for the quotient norm. The uniform upper estimate extends to finite connected gluing graphs with one retained Euclidean end at every vertex and a fixed finite family of smooth templates.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
The Riesz transform compares first-order differential estimates with the spectral square root of the Laplacian. Its Euclidean $L^p$ theory covers the full interval $1<p<\infty$, but the range of boundedness on a complete manifold also reflects its global geometry. For a smooth connected manifold of dimension $n\ge3$ with finitely many exact Euclidean ends, Carron, Coulhon and Hassell \cite{CCH} showed that the ordinary transform is bounded for $1<p<n$ and not bounded for $p\ge n$ if there is more than one end. Their analysis connects the obstruction to low-frequency behavior and to $L^p$ cohomology. The quotient by gradients of finite-energy harmonic functions retains the local differential content of the transform while permitting the removal of its harmonic component. Controlling this quotient independently of the number of ends requires estimates that do not deteriorate as the compact joining region grows.

Against this background, He \cite[Corollary D]{He} controls the transform after subtraction of finite-energy harmonic gradients for a fixed number of Euclidean ends. His Problem~8.3 asks for an estimate uniform over the number of fixed-neck Euclidean pieces arranged in a chain, including the critical exponent $p=n$. The growth in the large-scale volume coefficient means that estimates depending on global doubling constants or on separate heat estimates for the ends do not automatically yield a uniform answer. We establish uniform control of the full compact-core source region and use it to construct a subtraction independent of $p$. The estimate has linear growth in $p$, and a localized Euclidean lower bound gives the same order for the quotient norm. The extension from chains to general finite connected gluing graphs is made under the fixed-template assumptions below.

Fix $n\ge3$. Let $M_m$ be the complete smooth connected manifold formed by gluing $m\ge2$ Euclidean copies by identical smooth necks in a chain, with the same disjoint attaching regions in each interior copy. Each copy retains one Euclidean end. More generally consider any finite connected gluing graph with the following properties: each piece has an exterior Euclidean end, the pieces, necks and actual local gluing metrics come from a fixed finite collection of smooth templates, and hence the degrees and local smooth coordinate geometry are uniformly bounded. Cutting each neck at its middle hypersurface partitions the manifold into auxiliary cells, each retaining one Euclidean end, for localized energy estimates. Write $L=d^*d$, $\mathcal R=dL^{-1/2}$ and $\mathcal N$ for the complex linear span of gradients of finite-energy harmonic functions. Norms on forms use the metric.
\begin{theorem}\label{thm:main}
There exists a linear map $A_m:C_c^\infty(M_m)\to\mathcal N$ independent of $p$ such that
\[
 \|(\mathcal R-A_m)f\|_p\le Cp\|f\|_p,\qquad 2\le p<\infty.
\]
Furthermore the quotient norm satisfies
\begin{equation}\label{eq:main}
 c_n p\le \sup_{0\ne f\in C_c^\infty(M_m)}
 \frac{\inf_{\xi\in\mathcal N}\|\mathcal Rf-\xi\|_p}{\|f\|_p}
 \le Cp .
\end{equation}
The constants are independent of $m$ and of the particular finite connected gluing graph satisfying the fixed-template assumptions. The upper constant may depend on the templates; the lower constant depends only on $n$. For $2\le p<n$, the uncorrected transform is also bounded uniformly in the number of ends, with a constant allowed to depend on $p$.
\end{theorem}
The finite-energy gradients belong to $L^p$ for $p\ge2$: uniform local interior gradient bounds on harmonic functions (or local mean-square estimates for their harmonic one-forms) control their supremum by their global energy norm, and interpolation yields the $L^p$ bounds. The quotient lower bound also holds when $\mathcal N$ is replaced by any linear subspace of $L^p$ forms whose restrictions to the Euclidean ends have harmonic components.

Section~\ref{sec:core} establishes uniform core energy and heat-decay estimates, which Section~\ref{sec:diff} uses for the core-source resolvent difference. Section~\ref{sec:high} treats the high frequencies; Section~\ref{sec:sub} constructs the harmonic correction and proves the upper bound at all stated exponents. Section~\ref{sec:lower} obtains the lower bound from a Euclidean ball.

\section{Uniform estimates for the combined core}\label{sec:core}
Choose identical Euclidean radial coordinates $r$ outside radius $R_0$ in every end. Write $C_S$ for the complement of the union of $r>S$ exterior tails. Fix $R>2R_0$ large enough for all later compact supports. All constants depending on this fixed radius remain uniform over the finite graph. Set $G_k=(L+k^2)^{-1}$ for $k>0$; we define $G_0$ on compact-core sources by energy.
\begin{lemma}\label{lem:energy}
For every $S\ge2R$ and compactly supported smooth $v$,
\begin{equation}\label{eq:cell}
 \int_{C_S}|v|^2\,d\mu\le CS^2\int_M|dv|^2\,d\mu .
\end{equation}
For sources $f$ supported in $C_R$ there is an energy solution $G_0f$ with $\|dG_0f\|_2\le C\|f\|_2$, and $\|dG_kf\|_2\le C\|f\|_2$ uniformly in $k>0$.
\end{lemma}
\begin{proof}
Along each exterior ray, compact support and Cauchy--Schwarz give
\[
 |v(r,\omega)|^2\le
 \left(\int_r^\infty |\partial_s v|^2s^{n-1}\,ds\right)
 \frac{r^{2-n}}{n-2}.
\]
Multiply by $r^{n-1}$, integrate from $R_0$ to $S$, and bound the inner energy by its full ray integral. This gives $CS^2$ times the energy of the end. In each truncated cell take a Poincar\'e estimate with the mean anchored to the fixed outer annulus $R<r<2R$. To obtain it from the usual mean Poincar\'e inequality on the compact connected cell, bound the squared difference of the two means by the integral of $|v-v_{\rm cell}|^2$ on that annulus divided by its volume. Its volume is fixed, so this gives a template-uniform constant. The ray inequality controls its annular $L^2$ norm. The truncated cells range over finitely many templates; their interiors are disjoint, as are the Euclidean tails. Summation gives \eqref{eq:cell} with no count factor.
The estimate extends to the energy completion of compactly supported smooth functions, whose elements have locally defined $L^2$ representatives. A core source gives a bounded linear functional on the energy Hilbert space by \eqref{eq:cell}; Riesz representation defines $G_0f$. Testing the equation of $G_kf$ against itself and using the same estimate gives $\|dG_k f\|_2\le C\|f\|_2$. For $G_0$ use the representation bound. On increasing relatively compact smooth Dirichlet domains these energy solutions are orthogonal projections in the energy Hilbert space, converging in energy. For nonnegative sources the Dirichlet solutions increase by the maximum principle, so their limit is the minimal positive Green potential. The local representatives and the energy limit agree by \eqref{eq:cell}.
\end{proof}

\begin{lemma}\label{lem:heat}
The positive heat semigroup satisfies
\[
 \|e^{-tL}1_{C_R}\|_{2\to2}^2\le C(1+t)^{-n/2}
\]
with the same independence from the number of ends.
\end{lemma}
\begin{proof}
By positivity it suffices to bound the heat output for a nonnegative source $f$ supported in $C_R$ with $\|f\|_2=1$. For $0<k\le1$, let $b_i$ be the supremum of $G_kf$ on $r=3R$ in end $i$. Interior elliptic estimates on a fixed surrounding annulus, where the equation is homogeneous, bound $b_i^2$ by a fixed multiple of the local squared $L^2$ norm. These annuli are disjoint and lie in $C_{4R}$. Lemma~\ref{lem:energy} therefore gives $\sum_i b_i^2\le C$. On each end the positive Euclidean resolvent kernel is
\[
 J_k(x)=\int_0^\infty (4\pi s)^{-n/2}
               \exp(-|x|^2/(4s)-k^2s)\,ds.
\]
For $k\le1$ it has a fixed positive lower bound at $|x|=3R$. In addition, for $k\ge0$, $x\ne0$,
\begin{equation}\label{eq:jk}
 |J_k(x)|+|x||dJ_k(x)|\le C|x|^{2-n}e^{-c k|x|}.
\end{equation}
For this, retain a fraction of the Gaussian factor and use $|x|^2/(8s)+k^2s\ge c k|x|$. Integrating the remaining Gaussian factor with $s^{-n/2}$ or the derivative weight $|x|^2s^{-n/2-1}$ gives the bound by $s=|x|^2/v$. Comparison on the exterior with a multiple of $b_iJ_k$ gives
\begin{equation}\label{eq:tail}
 0\le G_k f(r,\omega)\le C b_i r^{2-n}e^{-ckr}\qquad(r\ge3R).
\end{equation}
For $k>0$, both $G_kf$ and $C b_i J_k$ belong to $H^1(\{r>3R\})$. Their positive-part difference $w=(G_kf-C b_iJ_k)_+$ has zero trace on $r=3R$. Multiplying $w$ by compactly supported distance cutoffs with derivatives bounded by $C/R'$ gives zero-trace compactly supported tests converging to $w$ in $H^1$ as $R'\to\infty$. The weak homogeneous shifted equation then gives $\|dw\|_2^2+k^2\|w\|_2^2=0$, which proves the comparison.

For large $t$, write $k=t^{-1/2}$, $U_t=G_kf$ and let $D_t$ be the union of all tails $r>\delta\sqrt t$, with $\delta>0$ fixed small. By \eqref{eq:cell},
\begin{equation}\label{eq:absorb}
 \|v\|_2^2\le\|1_{D_t}v\|_2^2+C\delta^2 t\|dv\|_2^2.
\end{equation}
For $t$ large enough so that $\delta\sqrt t\ge3R$, \eqref{eq:tail} gives
\[
 t^{-2}\|1_{D_t}U_t\|_2^2
 \le Ct^{-2}\sum_i b_i^2\int_{\delta\sqrt t}^\infty
             r^{3-n}e^{-cr/\sqrt t}\,dr
 \le C_\delta t^{-n/2}.
\]
The last identity uses $r=\sqrt t\,u$; the integral in $u$ is finite because its lower limit is positive.

We now convert the resolvent tail estimate into heat decay by spectral absorption. Put $u_s=e^{-sL}f$, $w_t=2t^{-1}\int_{t/2}^t u_s\,ds$. The Laplace integral $U_t=\int_0^\infty e^{-s/t}u_s\,ds$ and positivity give $0\le w_t\le2e U_t/t$. The spectral multiplier of $w_t$ lies between $e^{-t\lambda}$ and $e^{-t\lambda/2}$. Hence, writing $N(t)=\|u_t\|_2^2$,
\[
 N(t)\le\|w_t\|_2^2,\qquad
 t\|dw_t\|_2^2\le N(t/4)
\]
because $t\lambda e^{-t\lambda}\le e^{-t\lambda/2}$. Apply \eqref{eq:absorb} to $w_t$ and use the tail bound to get
\[
 N(t)\le C_\delta t^{-n/2}+C\delta^2 N(t/4).
\]
Choose $C\delta^2 4^{n/2}\le1/2$. Upon multiplication by $t^{n/2}$, iteration down to the fixed initial time interval gives a uniform bound by a geometric series and the contraction estimate there. Positivity gives domination of signed or complex inputs by the corresponding absolute-value input, proving the operator norm bound.
\end{proof}

\section{Resolvent difference estimates in all finite exponents}\label{sec:diff}
\begin{lemma}\label{lem:grad}
For $f$ supported in $C_R$, $0<k\le1$ and $2\le p<\infty$ the following hold with constants uniform in $p$ and in the graph:
\begin{align}
 \|dG_0f\|_p+\|dG_kf\|_p&\le C\|f\|_p,\notag\\
 \|d(G_0-G_k)f\|_p&\le Ck^{1-1/p}\|f\|_p.\label{eq:grad}
\end{align}
\end{lemma}
\begin{proof}
\noindent\textbf{Barrier construction.} Construct a positive supersolution $W$ for $1_{C_R}$. On the compact domain $C_{2R}$ solve $Lv=1$ with zero boundary at the exterior sphere of each cell; $v\ge0$. The supremum $T=\sup v$ is uniformly bounded as follows. Standard boundary gradient estimates on a fixed collar give $|dv|\le C(T+1)$ there. If $T\ge1$, then $v\le T/2$ throughout a sufficiently thin fixed collar, using its zero boundary values. At a maximum point choose a path inside its truncated cell to a point in the collar at a fixed positive distance from the outer boundary. The maximum point is outside the thin collar. Such paths, with distance from outer boundaries uniformly positive and a bounded number of fixed-size overlapping coordinate balls, follow from the finitely many connected compact cell templates; cutting surfaces are not boundaries of the PDE. On these balls $T-v$ is nonnegative, has absolute right side one, and vanishes at the initial point. The inhomogeneous interior Harnack inequality along the finite chain bounds its terminal value by a constant depending only on the templates. Since that value is at least $T/2$, this proves the uniform estimate. The collar gradient is then uniformly bounded too.

Inside $C_{2R}$ set $W=v+A$, and on each exterior set $W=A(2R/r)^{n-2}$ for a fixed sufficiently large $A$. This is continuous, and the exterior normal derivative in the increasing $r$ direction at $2R$ is $-(n-2)A/(2R)$, at most the corresponding interior derivative. Integration by parts shows that the interface contribution to $LW$ is the interior derivative minus the exterior derivative and is nonnegative. Inside, $LW=1$, outside it is zero. Thus $LW\ge1_{C_R}$ distributionally. Comparison on finite exhausting Dirichlet domains and their monotone limit gives
\begin{equation}\label{eq:bar}
 0\le G_0 1_{C_R}\le W,\qquad
 \|W\|_\infty\le C,\quad W\le Cr^{2-n}\quad(r\ge2R).
\end{equation}
The same construction works with any fixed enlargement of the core.

\noindent\textbf{Uniform $L^\infty$ estimates.}
Let $f$ be supported in $C_R$ with $|f|\le1$, and let $G_{0,N},G_{k,N}$ denote the Dirichlet Green and shifted resolvent on a smooth exhaustion $\Omega_N\supset C_{2R}$. The finite-domain resolvent identity and positivity give
\begin{align*}
 |(G_{0,N}-G_{k,N})f|
 &=k^2|G_{k,N}G_{0,N}f|\\
 &\le k^2G_{k,N}G_{0,N}|f|
 \le k^2G_{k,N}W.
\end{align*}
The nonnegative Dirichlet potentials increase to their minimal potentials, in particular $G_{k,N}W\uparrow G_kW$ (bounded by $k^{-2}\|W\|_\infty$). For signed or complex sources the limits of the left-hand resolvents follow by applying monotone convergence separately to the positive and negative parts of the real and imaginary components, using their domination by $W$. The $G_{0,N}$ limit agrees with the energy solution by Lemma~\ref{lem:energy}; the shifted limit is the Friedrichs resolvent. Hence $|(G_0-G_k)f|\le k^2G_kW$ almost everywhere. We bound this last expression. Its contribution from $C_{2R}$ is $O(k^2)$ by \eqref{eq:bar} for the enlarged core and positivity $G_k\le G_0$. On $r>1/k$, outside the core, $W\le C k^{n-2}$ and $k^2G_k1\le1$ by the heat contraction. In the remaining exterior range $2R<r<1/k$ (if nonempty) the source is bounded by $Cr^{2-n}$. Define there and throughout the ends
\[
 B(r)=\int_{\max(r,2R)}^\infty
       s^{1-n}\int_{2R}^s\tau 1_{\{\tau\le1/k\}}\,d\tau\,ds.
\]
Extend by its common constant value to the core. Its radial derivative at $2R$ is zero. Differentiation gives $LB=r^{2-n}1_{\{2R<r<1/k\}}$ without an interface term. Fubini gives $\sup B\le C\int_{2R}^{1/k}\tau^{3-n}\,d\tau\le C/k$ for $n\ge3$. Comparison yields the contribution $Ck^2\sup B\le Ck$. The three ranges together give $\|(G_0-G_k)f\|_\infty\le Ck\|f\|_\infty$, including the case $1/k\le2R$.

Uniform fixed-radius interior estimates on smooth charts applied to $G_0 f$ and $(G_0-G_k)f$ now give
\[
 \|dG_0 f\|_\infty\le C\|f\|_\infty,\qquad
 \|d(G_0-G_k)f\|_\infty\le C k\|f\|_\infty.
\]
Indeed, the right-hand sides of their equations are $f$ and $k^2G_kf$, respectively; by \eqref{eq:bar} the latter is at most $Ck^2\|f\|_\infty$. The gradient estimate follows, for example, from uniform local $W^{2,q}$ bounds and embedding for fixed $q>n$.

\noindent\textbf{$L^2$ difference and interpolation.} Write the spectral measure of $f$ as $d\omega_f(\lambda)$. Lemma~\ref{lem:heat} implies absence of an atom at zero for such sources, and
\[
 \int\lambda^{-1}\,d\omega_f=\int_0^\infty\|e^{-sL/2}f\|_2^2\,ds\le C\|f\|_2^2.
\]
Thus the gradient energy limit coincides with the energy solution from Lemma~\ref{lem:energy}. The squared difference norm is bounded by
\begin{align*}
 \int\frac{k^4}{\lambda(\lambda+k^2)^2}\,d\omega_f
 &\le\int_0^\infty (1-e^{-sk^2})\|e^{-sL/2}f\|_2^2\,ds\\
 &\le C\|f\|_2^2\int_0^\infty \min(sk^2,1)(1+s)^{-n/2}\,ds
 \le Ck\|f\|_2^2.
\end{align*}
The first inequality holds since the Laplace multiplier on the right is $k^2/[\lambda(\lambda+k^2)]$. Split the last integral at $1$ and $k^{-2}$: the middle bound for $n=3$ is $Ck^2(k^{-1}-1)$ and the last $Ck$; for greater $n$ the integrands are smaller. Interpolation of $L^2$ and $L^\infty$ bounds gives the difference estimate with exponent $(1/2)(2/p)+1(1-2/p)=1-1/p$. The $dG_0$ bound follows from its energy and supremum estimates, and the triangle inequality bounds $dG_k$. All constants remain uniform.
\end{proof}

\section{High-frequency estimates}\label{sec:high}
The spectral formula
\begin{equation}\label{eq:spec}
 \mathcal R=\frac2\pi\int_0^\infty dG_k\,dk
\end{equation}
holds strongly in $L^2$ through truncated integrals. In fact, factoring out $dL^{-1/2}$ leaves the multiplier $(2/\pi)\int\sqrt\lambda/(\lambda+k^2)\,dk$ over the truncated range, bounded by one and tending to one for positive $\lambda$. The zero eigenspace is trivial since a zero-energy $L^2$ function is constant and the volume is infinite.

\begin{proposition}\label{prop:high}
For $2\le p<\infty$, the high-frequency operator $\int_1^\infty dG_k\,dk$ has $L^p$ operator norm at most $Cp$, independently of the graph. The corresponding Euclidean high- and low-frequency operators have norms at most $C_n p$.
\end{proposition}
\begin{proof}
Uniform local metric geometry gives a fixed $a\ge1$ with $\mathrm{Ric}\ge-a^2g$. Carbonaro and Dragi\v{c}evi\'c \cite[Corollary~4]{CD} give the shifted Riesz bound $\|d(L+a^2)^{-1/2}\|_{p\to p}\le Cp$ for $p\ge2$ (real and imaginary parts can be estimated separately). The range condition in that corollary is automatic for $a>0$, since $(a^2+L)^{-1}$ is the bounded inverse on $L^p$ given by the shifted heat integral. For $k\ge1$, $\|G_k\|_{p\to p}\le k^{-2}$ by heat contraction. Also $\|dG_k\|_{p\to p}\le C/k$: the $L^2$ bound is spectral, and on a ball of radius $c/k$, rescaling the interior estimate for $(L+k^2)u=f$ gives
\[
 |du|\le C(k\|u\|_\infty+k^{-1}\|f\|_\infty)
 \le C k^{-1}\|f\|_\infty.
\]
Interpolating between $L^2$ and $L^\infty$ gives $\|dG_k\|_{p\to p}\le C/k$ for all $p\ge2$. The spectral integral for $(\pi/2)d(L+a^2)^{-1/2}$ differs from $\int_1^\infty dG_k\,dk$ by the shifted integral on $0<k<1$, bounded in norm since $a\ge1$, and the high-frequency resolvent difference
\[
 dG_k-dG_{\sqrt{k^2+a^2}}=a^2dG_kG_{\sqrt{k^2+a^2}},
\]
whose norm is bounded by $Ca^2k^{-3}$. The difference is norm-integrable, so the high-frequency operator is well defined by the spectral limit and
\begin{equation}\label{eq:high}
 \left\|\int_1^\infty dG_k\,dk\right\|_{p\to p}\le Cp .
\end{equation}
The same high-frequency bound holds in Euclidean space. Its full Riesz transform likewise satisfies $\|\mathcal R_{\mathbb R^n}\|_{p\to p}\le C_n p$ by weak-type $(1,1)$ and $L^2$ estimates, interpolation and duality. Subtracting the high-frequency operator from $(\pi/2)\mathcal R_{\mathbb R^n}$ gives the Euclidean low-frequency bound.

For later use, on every smooth compactly supported input $g$ the high-frequency truncations converge strongly in $L^p$ as well as $L^2$. Indeed, $dG_k g=k^{-2}dg-k^{-2}dG_kLg$ and the bound $C/k$ give an integrable tail in each norm. For a smooth compactly supported Euclidean input, \eqref{eq:jk} gives
\[
 |dJ_k(x)|\le C|x|^{1-n}\qquad(0<k\le1).
\]
The bound splits into an integrable kernel on $|x|\le1$ and an $L^p$ kernel on $|x|>1$ for $n\ge3$, $p\ge2$. Young's inequality gives a uniform bound on the low-frequency integrand in $L^p$ by $C(\|g\|_p+\|g\|_1)$, so its integrals converge strongly as the lower cutoff tends to zero. These strong limits agree with the spectral operators by local convergence in measure.
\end{proof}

\section{Subtraction of the zero-frequency harmonic term}\label{sec:sub}
Take identical smooth endpoint cutoffs $\chi_i$ supported in end $i$, zero for $r\le2R_0$ and one for $r\ge3R_0$. Choose $\zeta_i$ zero for $r\le5R_0$ and one for $r\ge6R_0$. Let $f_i=\zeta_i f$ as a function on the corresponding full $\mathbb R^n$ by zero extension and $f_c=f-\sum_i f_i$, extending back to the manifold on their supports. Enlarge the fixed $R$ in the core estimates to contain all these transition supports. Define
\[
 v_i(k)=J_k*f_i,\qquad \alpha_i(k)=v_i(k,0),\qquad
 H_i=\chi_i-G_0(L\chi_i).
\]
The source in the last potential is compactly supported; $LH_i=0$ and $dH_i$ has finite energy by Lemma~\ref{lem:energy}. By \eqref{eq:bar}, $H_i$ tends to $1$ along its designated end and to zero along the others. Their sum equals one: the difference is harmonic and tends to zero on all finitely many ends, so comparison on exhausting compact domains gives zero. Define
\begin{equation}\label{eq:correct}
 A_m f=\frac2\pi\sum_i\left(\int_0^1\alpha_i(k)\,dk\right)dH_i.
\end{equation}
For compactly supported smooth inputs each coefficient integral exists by the local kernel estimate \eqref{eq:jk}. This defines a linear map into $\mathcal N$ independent of $p$.

\begin{lemma}\label{lem:identity}
For $0<k\le1$, set
\[
 F_k=\sum_i \alpha_i(k)L\chi_i,\qquad
 Z_k=\sum_i\{(v_i-\alpha_i(k))L\chi_i-2\langle d\chi_i,dv_i\rangle\}.
\]
Then the following identity holds:
\begin{equation}\label{eq:id}
\begin{split}
 dG_kf-\sum_i \alpha_i(k)dH_i
 ={}&\sum_i\chi_i dv_i+\sum_i(v_i-\alpha_i(k))d\chi_i\\
 &+dG_k(f_c-Z_k)+d(G_0-G_k)F_k.
\end{split}
\end{equation}
\end{lemma}
\begin{proof}
The product rule and $\chi_i f_i=f_i$ give
\[
 (L+k^2)\sum_i\chi_i v_i=\sum_i f_i+F_k+Z_k.
\]
All terms for $k>0$ may be treated in $L^2$, where the positive shifted inverse is unique. Apply that inverse and subtract $\sum_i\alpha_i(k)dH_i$, using $H_i=\chi_i-G_0L\chi_i$. This proves \eqref{eq:id}.
\end{proof}
The source $F_k$ enters through the resolvent difference, whose $k^{1-1/p}$ gain will ensure low-frequency integrability at $p=n$.

Take $S_l=2^lS_0$, $l\ge0$, where $S_0=5R_0\ge1$ after fixing the radial scale. Put
\[
 b_l=\left(\sum_i\|1_{\{S_l\le r<2S_l\}}f_i\|_p^p\right)^{1/p}\le\|f\|_p.
\]
\begin{lemma}\label{lem:shells}
For $0<k\le1$ and $2\le p<\infty$,
\begin{align}
 \|F_k\|_p&\le C\sum_{l\ge0} S_l^{2-n/p}e^{-ckS_l}b_l,\notag\\
 \|Z_k\|_p+\left\|\sum_i(v_i-\alpha_i(k))d\chi_i\right\|_p
 &\le C\sum_{l\ge0} S_l^{1-n/p}e^{-ckS_l}b_l.\label{eq:shell}
\end{align}
The constants are uniform in $p$ and the graph.
\end{lemma}
\begin{proof}
On the transition annulus and along the segment from the origin to that annulus, each contributing input at scale $S_l$ lies a distance comparable to $S_l$ away. Formula \eqref{eq:jk} bounds its kernel by $CS_l^{2-n}e^{-ckS_l}$, and its derivative by $CS_l^{1-n}e^{-ckS_l}$. Integrating on the input shell by H\"older costs at most $CS_l^{n/p'}$; controlling $v_i-\alpha_i(k)$ by the derivative along that segment costs only a fixed factor. The cutoff derivatives have fixed bounded support and norms. Since distinct ends have disjoint transition supports, the sum in $i$ is measured by the $\ell^p$ norm, then Minkowski sums $l$. This gives \eqref{eq:shell}.
All constants can be chosen uniform in $p\ge2$ since the fixed geometric volume factors raised to $1/p$ or $1/p'$ are uniformly bounded.
\end{proof}

\begin{proof}[Proof of the upper bounds in Theorem~\ref{thm:main}]
Integrate \eqref{eq:id} over $0<k<1$. The first term is bounded by $Cp\|f\|_p$ using the Euclidean low-frequency estimate and the disjoint output ends. The integral of $dG_k f_c$ is bounded by $C\|f\|_p$ by Lemma~\ref{lem:grad}. The second term and $dG_k Z_k$ have bound $C\sum_l S_l^{-n/p}b_l$, because $\int_0^1e^{-ckS_l}\,dk\le C/S_l$. The last term is bounded using \eqref{eq:grad} and
\[
 \int_0^1 k^{1-1/p}e^{-ckS_l}\,dk
 \le C S_l^{-2+1/p}.
\]
The constant is uniform since the power $1-1/p$ lies in $[1/2,1)$; substitute $s=kS_l$ and extend to infinity. Its norm is therefore bounded by $C\sum_l S_l^{-(n-1)/p}b_l$. For either exponent, summing $b_l\le\|f\|_p$ gives at most $Cp\|f\|_p$: explicitly, the geometric factor is bounded by $(1-2^{-c_n/p})^{-1}\le C_n p$. The powers are strictly positive in the denominators, including at $p=n$.

For $f\in C_c^\infty(M_m)$, integrate \eqref{eq:id} over $[\varepsilon,1]$ and add the high-frequency integral $\int_1^M dG_k f\,dk$ to both sides, with $0<\varepsilon<1<M$. The left side converges in $L^2$ to $(\pi/2)(\mathcal R-A_m)f$ by \eqref{eq:spec} and convergence of the scalar coefficient integrals in \eqref{eq:correct}. On the right, the error integrals converge in both $L^2$ and $L^p$ by the displayed majorants, applied also at $p=2$. The Euclidean low-frequency term and manifold high-frequency term converge strongly in both norms by Proposition~\ref{prop:high}, since $f$ and the $f_i$ are smooth and compactly supported. Multiplication by the cutoffs and extension to the disjoint ends are bounded in these norms. On each compact set, both norm convergences imply local convergence in measure, whose limit is unique up to null sets. The resulting identity therefore holds almost everywhere, with the stated $L^p$ bounds. Combining with \eqref{eq:high} proves the claimed corrected estimate and the quotient upper bound. If $2\le p<n$, the unremoved term $\sum_i \alpha_i(k)dH_i$ can be estimated as $\sum_i \alpha_i(k)d\chi_i-dG_0F_k$; the same first-shell estimate and Lemma~\ref{lem:grad} yield after integration the summable weight $S_l^{1-n/p}$. This proves the final uncorrected assertion of Theorem~\ref{thm:main}.
\end{proof}

\section{A lower bound from a Euclidean ball}\label{sec:lower}
Fix a ball $B_*$ in one Euclidean end such that its doubled ball lies within $\zeta_i=1$ and is separated from the transition support of $\chi_i$.
\begin{lemma}\label{lem:local}
For $f\in C_c^\infty(B_*)$ and $2\le p<\infty$,
\begin{equation}\label{eq:local}
 \|\mathcal Rf-\chi_i\mathcal R_{\mathbb R^n}f\|_p
 \le C_{B_*}\|f\|_1.
\end{equation}
Here the Euclidean term is extended by zero outside the end.
\end{lemma}
\begin{proof}
The product rule before subtraction gives
\[
 dG_kf=\chi_i dv_i+v_i d\chi_i-dG_k[L,\chi_i]v_i,
\]
where $[L,\chi_i]v_i=v_iL\chi_i-2\langle d\chi_i,dv_i\rangle$. On the fixed transition support, \eqref{eq:jk} gives $|v_i|+|dv_i|\le C_{B_*}e^{-ck}\|f\|_1$ for all $k>0$. The norms of the commutator and the cutoff term there have the same bound for $p\ge2$, uniformly in $p$. Applying Lemma~\ref{lem:grad} for $0<k\le1$ and the gradient bound $C/k$ for $k\ge1$ controls the commutator integral. Integrating the errors in \eqref{eq:spec} yields \eqref{eq:local}. The strong $L^2$ and $L^p$ limits agree as in Section~\ref{sec:sub}.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:main}]

For any nonzero $\varphi\in C_c^\infty(\mathbb R^n)$ and fixed $p$, take $f_\epsilon(x)=\epsilon^{-n/p}\varphi((x-x_*)/\epsilon)$, supported in the ball for sufficiently small $\epsilon>0$. Its $L^p$ norm is $\|\varphi\|_p$ and its $L^1$ norm is $\epsilon^{n(1-1/p)}\|\varphi\|_1\to0$. Choose a finite-energy harmonic gradient combination $\xi_\epsilon$ with distance to $\mathcal Rf_\epsilon$ within $\epsilon$ of the infimum. Since zero is an available approximation, \eqref{eq:local} and the Euclidean bound give $\|\xi_\epsilon\|_p\le 2\|\mathcal Rf_\epsilon\|_p+\epsilon\le C_{p,\varphi}$. On the Euclidean ball each component of $\xi_\epsilon$ is harmonic. The interior mean-value inequality and H\"older give a uniform supremum bound on the concentric half ball. Thus for every fixed $A>0$, on the ball of radius $A\epsilon$ its $L^p$ norm tends to zero. The Riesz transform in Euclidean space commutes with dilations and translations with the indicated normalization. By restricting \eqref{eq:local} and the quotient estimate to this ball (where $\chi_i=1$) we find
\[
 \liminf_{\epsilon\downarrow0}\inf_{\xi\in\mathcal N}
 \|\mathcal R f_\epsilon-\xi\|_p
 \ge \|\mathcal R_{\mathbb R^n}\varphi\|_{L^p(B(0,A))}.
\]
Let $A\to\infty$ and divide by $\|\varphi\|_p$. Taking the supremum over the smooth nonzero $\varphi$ shows the quotient operator norm is no smaller than the Euclidean Riesz operator norm.

To verify $\|\mathcal R_{\mathbb R^n}\|_{p\to p}\ge c_n p$ for $p\ge2$, consider the first coordinate Riesz transform applied to $h=1_{(0,1)\times(-1,1)^{n-1}}$. At $x_1=-s$, $|x'|_\infty<1/2$, $0<s<1/8$, the first coordinate kernel has constant sign on the entire support. Restrict the integration to $0<y_1<1/4$ and $|y'-x'|<s+y_1$. This latter ball lies in the tangential support, and the absolute kernel is bounded below by $c_n(s+y_1)^{-n}$. Its tangential integration yields $c_n/(s+y_1)$, so
\[
 |\mathcal R_1 h(x)|\ge c_n\int_0^{1/4}\frac{dy_1}{s+y_1}
 =c_n\log\left(1+\frac1{4s}\right).
\]
For $0<s<e^{-2p}$ this is at least $c'_np$ since $p\ge2$. The region has measure $e^{-2p}$ in the $x_1$ coordinate times a fixed positive tangential measure; its $1/p$-power is bounded below independently of $p$. Meanwhile $\|h\|_p=2^{(n-1)/p}\le2^{(n-1)/2}$. The Euclidean $L^p$ operator bound permits approximation of $h$ by smooth compact inputs in $L^p$, proving the lower norm bound within the stated test class. Together with the upper bound in Section~\ref{sec:sub}, this establishes \eqref{eq:main}.
\end{proof}

\section*{Declaration of AI assistance}
OpenAI's ChatGPT and OpenAI Codex were used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}